\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The price of orientation},
pdfsubject={Active testing of orthogonal alignment from paired lines}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Lsg}{L_{\rm vec}}
\newcommand{\Lpr}{L_{\rm line}}
\newcommand{\sign}{\operatorname{sign}}
\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The price of orientation\par}
\vspace{.44em}
{\large Active testing of orthogonal alignment from paired lines\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
Two encoders supply paired unoriented lines. An observer may buy one bit per row to determine relative orientation. We test whether one orthogonal map fits almost surely within Euclidean error $\eta$, against mean squared error at least $\epsilon$ for every map. For $\eta\le\epsilon/(100\sqrt d)$ the sharp sign budget at constant confidence is
\[
 \boxed{\displaystyle
 B(d,m,\epsilon)=\frac{1}{\epsilon}
 +\frac{d\min\{m,d\}}{m^2\epsilon^2}}\,,\qquad
 m\gtrsim\frac{\sqrt d}{\epsilon},\quad q\le m.
\]
Here $m$ is the number of independent rows, and budget and feasibility are understood up to constants. One batch suffices even against adaptive lower bounds. If independent inputs are almost surely nonorthogonal, exact fitting costs only order $1/\epsilon$ signs at the same pool scale. At every positive tolerance in this range the hard laws can have a joint density and no exact orthogonal pairs. The proof limits both the contribution of individual points and the total influence of all points sharing a reference. A one-pass exact-null test takes $O(md^2)$ operations and $O(d^2)$ working words. At smaller positive tolerance a Schur complement gives the same resource bounds with two-sided error. Even a mean squared null of order $\epsilon^2/d$ with a sufficiently small constant preserves the statistical rate. Exact line testing and realizable map learning both take order $d/\epsilon$ rows.
\end{abstract}

\section{When is a measurement worth a sign?}

A direction extracted from a covariance or from an unordered change in a representation has a sign ambiguity. Two encoders may report the same change with opposite conventions. A single additional bit can specify which way round one pair goes. There are at least three different uses for these measurements. We could try to predict the missing correspondences, check that one transformation is compatible with the observations, or check compatibility after allowing signs to vary separately at every point. The sample costs differ even in a finite, noiseless model.

This paper studies testing with a random pool of paired observations. The distinction between the pool and the requested labels matters. Suppose the pool contains many repeated inputs. A tester may inspect the repeats before spending a bit. The hard distribution can place most visible repeats on coordinates where the labels are reliable. The resulting cost depends on how many such coordinates can hide those carrying incompatible labels. The converse in Section~\ref{sec:lower} already holds on a coordinate dictionary. The upper bound has to work on arbitrary vectors with a continuous group of possible maps.

\section{Observation model and rates}

Let $P$ be any Borel probability distribution on pairs $(x,y)$ of unit vectors in $\R^d$. No bound on the support size is assumed. Define
\[
 \Lsg(P)=\min_{T\in O(d)}\E\|Tx-y\|^2,\qquad
 \Lpr(P)=\min_{T\in O(d)}\E\min_{\sigma=\pm1}\|Tx-\sigma y\|^2 .
\]
A pool contains $m$ independent draws. For each the observer sees the two rank-one projectors $xx^\T$ and $yy^\T$, with their pairing. A request reveals one bit. More precisely, choose fixed canonical representatives of both lines, for example by making the first nonzero entry positive. The bit is the product of the two signs relating the actual vectors to these representatives. This recovers $(x,y)$ up to simultaneous negation, which leaves both costs unchanged. There is no global memory of previously requested orientations beyond the responses the observer has received. Repeated draws of the same line pair may have different latent bits.

The signed null requires a single $T\in O(d)$ with $\|Tx-y\|\le\eta$ almost surely. The alternative is $\Lsg\ge\epsilon$. At $\eta=0$ compactness makes the null equivalent to $\Lsg=0$. The line test distinguishes $\Lpr=0$ from $\Lpr\ge\epsilon$ with no requests. Intermediate instances carry no requirement. Both tests must succeed with probability at least $2/3$ on each promised distribution. Independent repetitions can change this to any fixed confidence less than one.

\begin{theorem}[Pool size and sign budget]\label{th:active}
For $d\ge 16$, $0<\epsilon\le 1/256$, $0\le\eta\le\epsilon/(100\sqrt d)$ and $1\le q\le m$, put
\[
 B(d,m,\epsilon)=\epsilon^{-1}
 +\frac{d\min(m,d)}{m^2\epsilon^2}.
\]
There are absolute constants $c,C>0$ with the following properties.
\begin{enumerate}
\item If $m\ge C\sqrt d/\epsilon$ and $q\ge C B(d,m,\epsilon)$, the signed test is possible with one-sided error and a single batch of at most $q$ requests.
\item If $m<c\sqrt d/\epsilon$ or $q<cB(d,m,\epsilon)$, no signed test succeeds uniformly, even allowing two-sided error and adaptive requests.
\end{enumerate}
The first assertion requires only exact inner products, graph operations and linear algebra on the observed vectors.
\end{theorem}

\begin{theorem}[Two comparisons]\label{th:compare}
In the same parameter range the line test requires and suffices with $\Theta(d/\epsilon)$ observations. With all orientations supplied, testing the signed null takes $\Theta(\sqrt d/\epsilon)$ observations. Learning an orthogonal map with expected squared loss at most $\epsilon$ on every realizable signed distribution takes $\Theta(d/\epsilon)$ observations, with expectation over training data, learner randomness and a new draw.
\end{theorem}

\smallhead{What controls the rates.}
There are two transitions. With $m\le d$ one pays for finding a conflicting pair in a large set. With $m\ge d$, the additional pool can be used twice. It identifies a small list on which to spend labels and increases the number of conflicts to find within that list. The second term then decreases quadratically in $m$, reaching the $\epsilon^{-1}$ floor at $m=d/\sqrt\epsilon$. When $\epsilon$ is very small the floor or a whole regime can fall outside the feasible range $q\le m$. The theorem is a pair of constant-factor implications, including in those cases.

\smallhead{Relation to active testing.}
Balcan et al.~\cite{active} introduced the pool model and studied the cluster assumption. Their Appendix G.1 already tests whether labels are constant on each of $N$ known groups with $O(1/\epsilon)$ labels from $O(N/\epsilon)$ examples. On matched axes $x=e_i$, $y=\pm e_i$, the signed loss is four times the mass of minority signs, summed over groups. This is precisely a cluster example. Passive tests for approximate functional dependencies also have a long history~\cite{akutsu}. Birthday-type tests below learning thresholds were studied by Kearns and Ron~\cite{ron}. Fei~\cite[Lemmas 4.6 and 5.1]{fei} gives a related forest coupling and a grid collision lemma. With axes as rows and signs as columns, the latter already implies the fully labeled upper bound for this special case, including the dependence on $\epsilon$. The same paper uses fractional matchings in its birthday bounds. Blum and Hu~\cite{tolerant} also study active estimation with a large unlabeled pool.

The issue here is the full distribution-free tradeoff, including arbitrarily oriented vector pairs and a pool whose marginal law is unknown to the tester. Neither a free choice of query location nor extra uncounted samples from that law are allowed. Providing the marginal would invalidate the hiding argument below.

\smallhead{Relation to alignment.}
The Gram and singular-value characterizations of orthogonal alignment are classical~\cite{schon}. For unoriented frames, Chien and Waldron~\cite{chien} characterize equivalence by products on a cycle basis. Related observables appear in determinant learning~\cite{dpp}. We use these characterizations as ingredients. The new question here concerns the number of sampled rows and individual orientations needed for a population decision. Estimating a general shape distance~\cite{shape} is a different statistical problem. Here the null imposes identities on every example. A small residual on average under the null need not have that effect.

\smallhead{A synchronization problem.}
On the real projective space $\mathbb{RP}^{d-1}$ each representative has two possible lifts. Reliable pairwise comparisons form a synchronization problem on $\mathbb Z_2$. Singer~\cite{singer} studies recovery of phases from offsets. Polarization methods for phase retrieval~\cite{polarized} also propagate information along a graph. Here the two lines are given on each row, the global isometry is unknown and the objective is to test a population claim with few absolute sign observations.

Sign choices also matter in distributed principal component analysis~\cite{garber}. Cross-model sparse autoencoders~\cite{usae} motivate comparing dictionaries. Disjoint supports can produce orthogonal components, while sparsity alone need not. Neither a dictionary correspondence nor a common orthogonal map is guaranteed in such applications. At zero tolerance, if independent input pairs have nonzero inner product almost surely, line feasibility on a finite sample leaves just one free sign. This observation concerns completion on a given pool. It does not by itself prove that a small random audit of the pool detects every population alternative. The continuous lower bound below shows how dramatically the meaning of such connectivity changes at positive tolerance.

\section{Two deterministic facts}

\begin{lemma}[Feasibility and completion]\label{lem:graph}
For signed observations feasibility is equivalent to equality of the two Gram matrices. For line observations take any representatives $x_i,y_i$. Test equality of the absolute Gram entries. On the graph with an edge $ij$ when $x_i^\T x_j\ne0$, require
\[
 b_i b_j=(x_i^\T x_j)/(y_i^\T y_j),\qquad b_i\in\{-1,1\}.
\]
The absolute-value test makes the nonzero patterns coincide and every displayed ratio a sign. Given the first test, the system is feasible exactly when an orthogonal line match exists. The image on the span of each component is then fixed up to one sign, independently across components.
\end{lemma}
\begin{proof}
Equal Grams give a well-defined norm-preserving linear map on the column span by taking the same linear combinations on both sides. Extend it to an orthogonal map by completing bases. For lines, the displayed equations give equal Grams after signing the targets. Propagating a root sign down each spanning tree determines all other signs and leaves only the remaining edges to check. Distinct components have orthogonal spans on both sides.
\end{proof}

In a feasible pool, fix a root for each component. Imagine seeing the true bit on every root. Complete all signs from those bits using Lemma~\ref{lem:graph}. Call a vertex a \emph{discrepancy} if its true bit differs from the completion. This is an analysis device. A single vertex can be checked with at most two requests by querying it and its root. All vertices outside the discrepancies fit one map. In particular, every disjoint collection of $h$ signed conflicts forces at least $h$ discrepancies. This remains true when a pair cannot be matched \emph{subject to respecting the other lines}, even if the pair on its own could be matched.

\begin{lemma}[Number of updates]\label{lem:rank}
Start with the empty line sample and insert rows until the first infeasibility. Among the feasible insertions, at most $2d-1$ have input outside every individual previous component span.
\end{lemma}
\begin{proof}
Use $\Phi=2\,\rank-(\text{number of components})$, initially zero and at most $2d-1$ on a nonempty sample. A rank increase adds at most one component. Without a rank increase an input outside every individual span must project nontrivially on at least two spans, merging their components. Either event raises $\Phi$ by at least one, even when both occur. Other insertions do not decrease it.
\end{proof}

\section{From mean error to disjoint witnesses}

Write $P'$ for a submeasure of $P$ obtained by deleting mass. Use unnormalized integrals for its loss. A signed conflict occurs when $x^\T x'\ne y^\T y'$. We need many conflicts even if all easy witnesses are deleted.

\begin{lemma}[Residual conflict mass]\label{lem:gram}
If $\Lsg(P)\ge\epsilon$ and at most $\epsilon/8$ mass is deleted, two independent draws both retained have
\[
 |x^\T x'-y^\T y'|>\epsilon/(4\sqrt d)
\]
with probability at least $\epsilon^2/(64d)$, measured before deletion.
\end{lemma}
\begin{proof}
For finite support put the retained vectors in columns of $X,Y$ multiplied by square roots of their retained masses. For general support use $Xf=\int xf\,dP'$ and $Yf=\int yf\,dP'$ on $L^2(P')$. Both maps vanish off the span of the $2d$ coordinate functions. Use any orthonormal basis of that finite-dimensional span. Write $G=X^\T X$, $H=Y^\T Y$. The squared Hilbert--Schmidt norm of the kernel difference is the double integral of squared Gram gaps, by expanding in this basis. As one row costs at most four,
\[
 \epsilon/2\le\Lsg(P')=\tr(G+H)-2\|XY^\T\|_*
 \le\|G^{1/2}-H^{1/2}\|_F^2
 \le\|G-H\|_*\le\sqrt{2d}\|G-H\|_F .
\]
Here $\|\cdot\|_*$ is the nuclear norm. Write $X=W_X G^{1/2}$ and $Y=W_Y H^{1/2}$ with $W_X,W_Y$ isometric on their respective initial spaces. Since $G^{1/2}H^{1/2}$ maps the support of $H$ into that of $G$, multiplication by these partial isometries preserves its nonzero singular values. Hence
\[
 \tr(G^{1/2}H^{1/2})\le\|G^{1/2}H^{1/2}\|_*=\|XY^\T\|_* .
\]
For the Powers--St\o rmer inequality~\cite{powers}, let $D=G^{1/2}-H^{1/2}$ with orthonormal eigenvectors $v_i$ and eigenvalues $\lambda_i$. Using $G-H=G^{1/2}D+DH^{1/2}$ gives
\[
 \|G-H\|_*\ge\tr((\sign D)(G-H))
 =\sum_i|\lambda_i|\langle v_i,(G^{1/2}+H^{1/2})v_i\rangle
 \ge\sum_i\lambda_i^2,
\]
since positivity bounds each inner product below by $|\langle v_i,Dv_i\rangle|$. The last inequality uses rank. Thus the retained integral of squared gaps is at least $\epsilon^2/(8d)$. Entries below or at the threshold contribute at most half of that, and each squared gap is at most four.
\end{proof}

\begin{lemma}[Matching in a random pool]\label{lem:matching}
Let a measurable symmetric edge relation on a probability space have the following property. Deleting any set of mass at most $a$ leaves product mass at least $b$ of ordered edges. Draw two independent lists of $n$ points. If $h=\min(na,n^2 b)\ge1$, the bipartite graph on list positions contains a matching of size at least $c h$ with probability at least $c$, for an absolute $c>0$. Vertices outside a specified subset may be isolated.
\end{lemma}
\begin{proof}
For finite support write $\mu_i$ for point masses. On the two copies of the support greedily allocate nonnegative weights $w_{ij}$ to edges with edge capacity $\mu_i\mu_j$ and endpoint capacity $\mu_i/(8n)$ on either copy. Visit each edge once, filling it as far as possible. If the saturated endpoints together have mass at least $a$ across both copies, then $\sum w_{ij}\ge a/(16n)$. Otherwise delete their union in the original space. Edges internal to the remainder reached their own capacities. Thus
\[
 \lambda=n^2\sum w_{ij}\ge\min(na/16,n^2 b).
\]
For general support use the same allocation in density form, with edge envelope one on permitted pairs, as proved in Section~\ref{sec:upper} without group caps. Saturating the marginal on a total mass of $a$ costs at least $a/(16n)$, and otherwise all remaining edges are filled. The density itself is the retention probability.

For finite support retain each sampled edge independently conditional on the lists, with probability $w_{ij}/(\mu_i\mu_j)$. The mean number $N$ retained is $\lambda$. Given a retained edge and the values at its endpoints, the expected number of other retained edges sharing a position is at most $1/4$. Thus the count $I$ of isolated retained edges satisfies
\[
 \E I\ge3\lambda/4,\qquad
 \E I^2\le\E N^2\le\lambda^2+5\lambda/4.
\]
For the last bound disjoint position pairs use independent data. Cauchy--Schwarz on the event $I\ge \E I/2$ gives the result. The thinning need never be implemented by the tester.
\end{proof}

\smallhead{A fully signed test.}
Taking $a=\epsilon/8$, $b=\epsilon^2/(64d)$ shows that $O(\sqrt d/\epsilon)$ oriented rows suffice. Split into a constant number of independent pairs of lists, each with $n$ a sufficiently large multiple of $\sqrt d/\epsilon$, and reject on any gap above the lemma's threshold. If a single map has pointwise error in norm at most $\epsilon/(100\sqrt d)$ on the support, the gap is at most twice that error, so this same rule still accepts. We next show how to extend this robustness to partial observations.

\section{Buying signs under bounded error}\label{sec:upper}

The proof uses no assumption that exact zero inner products occur. We first construct a graph of trustworthy comparisons. We will need many actual witnesses in this graph even when the signs are concentrated on very few groups.

\smallhead{Reliable edges.}
Write $\tau=\epsilon/(16\sqrt d)$ and $g=4\tau$. Under the null, every signed Gram difference is bounded by $2\eta<\tau$. On canonical representatives $u_i,v_i$ with actual relative signs $s_i$, put $a=u_i^\top u_k$, $b=v_i^\top v_k$. Reject if $\big||a|-|b|\big|>2\eta$ and otherwise link when $|a|\ge\tau$ with required parity $\operatorname{sign}(a b)$. This is sound on the null. A signed gap $|a-s_i s_k b|>g$ on the alternative certifies either a visible rejection or a violated link. Indeed when $|a|<\tau$ the gap is at most $2\tau+2\eta$ absent visible rejection. If $|a|\ge\tau$ then $b\ne0$ and the gap for a consistent parity is at most $2\eta$. In any retained graph reject inconsistent cycles. Otherwise choose a deterministic root per component and implied signs relative to that root. Define a discrepancy by disagreement with the implied sign after setting that root to its true bit. A discrepancy costs at most two requests to check. Every violated link needs a discrepant endpoint. Graph and all chosen roots are functions of visible data only.

The threshold proof does not require stability of the edge set under input perturbations. It requires the soundness of each \emph{accepted parity} and detection of \emph{large signed gaps}.

\subsection{Algorithm 1. A list and a fresh sample}
Use a constant number of independent attempts, each with four blocks of length $n\ge64\sqrt d/\epsilon$. Write
\[
 H=\min(n\epsilon,n^2\epsilon^2/d)\ge256.
\]
Set $L=\min(n,d)$. The following single procedure covers both pool regimes.
\begin{enumerate}
\item In the first block greedily retain a row as a reference unless its input has absolute inner product at least $\tau$ with some already retained reference. The set $A$ of retained rows has size at most $d(1-\tau^2)/(1-d\tau^2)\le2d$. For $k$ retained rows their Gram matrix has trace $k$, rank at most $d$ and squared Frobenius norm at most $k+k(k-1)\tau^2$. The trace bound of Welch~\cite{welch} gives the claim, and $k\le n$ also holds. For future rows, assign the first such reference when one exists. Call these rows regular and the rest exceptional. The assignment uses the fixed ordered $A$. The conditional exceptional mass $e(A)$ is nonincreasing as the references grow. In particular $k\le 2L$. Hence
\[
 n\,\mathbb E e(A)\le\mathbb E |A|\le2L .
\]
With probability at least $1/2$, $e(A)\le4L/n$. A random prefix works too. No earlier discarded row is needed.

\item The next two blocks $B_1,B_2$ form the core graph together with $A$. Include all pairwise checks there. In fact the complete bipartite checks between the two blocks together with regular-to-reference checks suffice. Construct
\[
 D=A\ \cup\ \{\text{exceptional positions of }B_1,B_2\}.
\]
\item Check $\lceil L/H\rceil$ uniform members of $D$ against their core roots. Sampling without replacement up to exhaustion can only help. Skip this attempt on $|D|>1440L$.
\item In a fourth independent block $C$, use the first $t=\lceil1/\epsilon\rceil$ fresh positions. For each assigned position check the visible edge to its reference, and compare its bit to the prediction from that reference's true bit. Also check the reference's bit against the prediction from its core root. Never recompute the core roots using $C$. Reject on any failure.
\end{enumerate}
Every list discrepancy causes rejection. The positions and comparisons use only lines and coins. At most $2\lceil L/H\rceil+3t$ bits are required since each fresh position can reuse its reference reply. We have
\[
 L/H\le 1/\epsilon + d\min(n,d)/(n^2\epsilon^2).
\]
Every comparison passes under the null.

\smallhead{Why a threshold path alone is insufficient.}
Take a prefix consisting of $x=y=e_1$. A hypothetical good regular row is $x=y=\tau e_1+\sqrt{1-\tau^2}e_2$. A sampled good representative $x=y=e_1$ has the same group. A fresh exception $(e_2,-e_2)$ has a large signed conflict with the hypothetical row. The prefix, the sampled representative and the exception admit a common \emph{exact} signed isometry. The row witnessing the conflict may be missing. Thus an arbitrary representative cannot be substituted in a covering argument merely because both are linked to that root. The joint capacities below account for this explicitly by using actual sampled conflicts. A log-determinant on the combined span also gives no automatic per-component guarantee when a vector lies wholly in that combined span and far from each individual span.

\subsection{Joint capacities for points and groups}
Condition on the prefix, including its hidden bits, with $e(A)\le4L/n$. A regular population row is bad if the reference edge fails the visible check or its true parity disagrees. If their mass is at least $\epsilon/64$ then except on list overflow the fresh block detects a failure with probability at least $1-e^{-1/64}$. Overflow has conditional probability at most $1/144$ by the mean list bound below and is independent of the fresh block. Otherwise delete them in the analysis. Partition the remaining regular rows by their assigned reference $j$ into groups of masses $p_j$. These groups need not have pairwise-compatible Gram entries. An exceptional row gets no group. The distinction between its position and its population value matters when the law has atoms.

Let $\mu$ denote the original signed law. Use the bipartite edge relation on two copies of the population where both endpoints survive deletion and the signed Gram gap exceeds $g$. Lemma~\ref{lem:gram} ensures that deleting any total mass at most $\epsilon/8$, including the bad rows, leaves product edge mass at least $\epsilon^2/(64d)$.

Put $c_j=1+p_j H/\epsilon$. Allocate weights as a density $0\le w\le\mathbf 1_{\rm edge}$ with respect to $\mu\otimes\mu$, satisfying on each side
\begin{itemize}\item the pointwise marginal bound $\int w(z,z')\,d\mu(z')\le1/(8n)$ and its transpose,
\item the group bound $\iint_{z\in j} w(z,z')\,d\mu(z)d\mu(z')\le c_j/n^2$ and its transpose.

\end{itemize}We can attain $\lambda=n^2\iint w=H/256$. In the finite case greedily visit all edges up to capacity. In general take a maximizer of total mass. This exists by weak compactness of a bounded weakly closed subset of the Hilbert space $L^2(\mu\otimes\mu)$. Nonnegative inequalities and the upper envelope are norm closed and convex, and marginalization is bounded linear by Jensen. Choose measurable versions and ignore the null sets of exceptional sections on the two sides. These choices only prove a conditional bound for each fixed good prefix. The observable algorithm uses measurable comparisons and fixed tie rules, and never selects a maximizing density across prefixes.

If the optimum $\lambda$ is smaller, delete from the original population the saturated points on both sides and every group saturated on either side. The mass cost is at most
\[
 \frac{16\lambda}{n}+\frac{2\epsilon\lambda}{H}
 \le\frac{18\epsilon}{256}.
\]
Together with the original $\epsilon/64$ this is less than $\epsilon/8$. On the remaining edges $w=1$ almost everywhere. Otherwise some subset of positive product mass has all remaining slacks bounded below by a common $\delta>0$ by a countable union over $\delta=1/r$. Increase $w$ by $\delta$ on that subset, preserving every constraint because the base law has mass one. This contradicts optimality. The residual conflict lemma gives $\lambda\ge n^2\epsilon^2/(64d)\ge H/64$, a contradiction. Rescale a larger allocation to obtain equality. Neither the allocation nor the deletion is computed by the tester.

\subsection{From the allocation to a small list of bits}
Conditionally on the two independent length-$n$ blocks, retain each bipartite position pair independently with probability $w(z,z')$. Use this auxiliary sampling only in the proof. Let $N,I$ be the total and isolated retained-edge counts. Then
\[
 \mathbb E N=\lambda,\qquad
 \mathbb E I\ge3\lambda/4,\qquad
 \mathbb E I^2\le\mathbb E N^2\le \lambda^2+5\lambda/4.
\]
Indeed given an edge and its endpoint values, the expected number of other retained edges sharing a position is at most $2(n-1)/(8n)\le1/4$ by the marginal bounds. Disjoint position pairs are independent. Consequently $\Pr(I\ge\lambda/2)\ge1/36$ by Cauchy--Schwarz and $\lambda\ge1$.

For side $a\in\{1,2\}$ let $Z_{ja}$ count retained edges whose endpoint on side $a$ is in regular group $j$. The same reasoning gives
\[
 \lambda_{ja}=\mathbb E Z_{ja}\le c_j,\qquad
 \mathbb E Z_{ja}^2\le\lambda_{ja}^2+5\lambda_{ja}/4.
\]
Indeed disjoint positions contribute at most the squared mean and the sharing estimate is an upper bound even after dropping the group restriction on the other edge. Hence
\[
 W=\sum_{j,a}Z_{ja}^2/c_j,\qquad
 \mathbb E W\le(9/4)\sum_{j,a}\lambda_{ja}\le9\lambda/2 .
\]
The conditional mean size of $D$ is at most $2L+2n(4L/n)=10L$. With probability at least $1/36-1/144-1/144=1/72$ all of
\[
 I\ge\lambda/2,\qquad W\le648\lambda,\qquad |D|\le1440L
\]
hold. This probability is over the fresh core and the auxiliary thinning, with no conditioning on the visible tests passing.

Assume this event. If a visible test has failed, rejection already occurs. Otherwise each isolated edge forces an endpoint discrepancy. At least $\lambda/4$ discrepant exceptional positions suffice for a hit in $D$ with fixed positive probability. If fewer, then at least $\lambda/4$ isolated edges have a regular discrepancy, since isolated edges share no position. Every retained regular endpoint is good. Its discrepancy forces its reference itself to be discrepant by the checked reference parity. Let $S$ be the set of discrepant references, a function of the signed core. Even for this data-dependent set, Cauchy gives
\[
 \lambda/4\le\sum_{j\in S,a} Z_{ja}
 \le\sqrt{2(|S|+p(S)H/\epsilon)\,W},\qquad p(S)=\sum_{j\in S}p_j .
\]
Consequently for the fixed number $\rho=1/(256\cdot64\cdot648)$, either $|S|\ge\rho H$ or $p(S)\ge\rho\epsilon$. In the first case the list check succeeds with probability at least $1-e^{-\rho/1440}$. The exceptional case above is at least as favorable. In the second case the independent block $C$ hits a good row with discrepant reference with probability at least $1-e^{-\rho}$. These statements hold conditional on the core, all its hidden bits and the thinning. The choice of $C$ does not enter $S$.

Thus one attempt has universal positive probability of rejecting every alternative. A fixed number of independent attempts suffices for error $1/3$, changing the pool and budget requirements by absolute factors. This gives the asserted rate under pointwise error. These constants demonstrate existence and would be poor engineering parameters.

\section{One pass over the observed lines}\label{sec:stream}

\begin{theorem}[Working storage]\label{th:space}
In exact real arithmetic, Algorithm 1 with every nonzero product linked at $\eta=0$ can be implemented with $O(md^2)$ operations and $O(d^2)$ working words, with one-sided error. For $0<\eta\le 10^{-5}\epsilon/\sqrt d$, a two-sided version needs $O(d^2\log(2d))$ words and $O(md^2\log(2d))$ elementary operations with classical products, or $O(md^2)$ with fast multiplication. Both attain Theorem~\ref{th:active}'s budget up to constants.
\end{theorem}
The direct guarded test at the larger tolerance of Theorem~\ref{th:active} uses $O(m^2d)$ operations, storing the vectors and a parity forest. No quadratic Gram array is required.
These are word bounds on exact reals and indices. An explicit list of output comparison triples may take $O(q)$ more space if stored. It can be written sequentially. Alternatively the bits can be read during the last block as soon as a comparison is fixed, without feedback into any later choice. All request indices are fixed by visible data and private coins alone. For literal single-batch output, use the sequential list with the parity of each check next to its two indices, and evaluate by reading this list alongside the answers, allowing repeated labels within the constant budget. This convention is relevant when $1/\epsilon$ exceeds $d^2$.

\subsection{The exact update}

Use Algorithm 1 with nonzero touches and equality checks when $\eta=0$. Greedy references are then pairwise orthogonal. Store them separately. In the core, insert each reference followed by the two fresh blocks into a structure storing for each current component an input basis $Q_j$, aligned target basis $R_j$ and one root. Columns are orthonormal, mutually orthogonal across components on each side. Feasible fits take $Q_j$ to $\sigma_j R_j$ for a free sign $\sigma_j$ equal to the true bit required at that root. For a new row $(u,v)$ compute $a_j=Q_j^\top u$, $b_j=R_j^\top v$ for every component. These projections take $O(d^2)$ combined.

If $a_j=0$ require $b_j=0$. Otherwise require $b_j=t_j a_j$ with $t_j\in\{\pm1\}$. The new bit $s$ must obey $\sigma_j=s t_j$ on every touched component. Form the residuals $u_0=u-\sum Q_j a_j$ and $v_0=v-\sum R_j b_j$. Require equal residual norms. If no component was touched the norm is one and a new root is born. Otherwise choose a touched root $k$ as survivor. Replace every touched $R_j$ by $t_k t_j R_j$, identifying root signs by the same multiplier. If the residual is nonzero, append $u_0/\|u_0\|$ and $t_k v_0/\|v_0\|$ to the merged bases. Use multiplier one for a new root. The incoming bit relative to its current root is $t_k$ or one, respectively. The conditions are necessary by projection. They suffice because the construction extends any survivor choice by a norm-preserving map on the residual and leaves the other components free. A nonzero projection corresponds exactly to a nonzero Gram entry with some previous row from that component. The represented constraints are therefore the full Gram-graph constraints.

Only at most $d$ roots can be born, since births increase rank. Retain old root pointers with parity offsets, or update the stored references to surviving roots explicitly. Keep a pointer and relative bit for the rows of $D$ only. If the list exceeds the cap, the attempt can accept immediately. Conditional on a good prefix this happens with probability at most $1/144$ and is independent of the fresh bad-regular test. Each insertion takes $O(d^2)$, with the bases using $O(d^2)$ working words. Checking a new line in a component of dimension $k_j$ by multiplying $R_j a_j$ is in general $O(d k_j)$, not $O(k_j)$ unless the coordinates have already been projected. The total still fits the bound.

\subsection{A sketch for nonzero noise}

Let the per-attempt block size be $n$, with
\[
 \lceil64\sqrt d/\epsilon\rceil\le n
 \le \max(\lceil64\sqrt d/\epsilon\rceil,\lceil d/\epsilon\rceil).
\]
Truncate any larger block length. This leaves the budget order unchanged because the label floor already dominates there. Thus $n^2\epsilon^2/d\le17 H$ for $d\ge16$. If $n\le d$ just store the two blocks and run the direct pairwise rule. Suppose $n>d$.

Use the same references $A$, assignments and exceptional list as Algorithm 1. Process each regular row in the two core blocks by checking its reference edge, then orient its output $v_i$ locally using the required relative sign $t_i$, giving $\tilde v_i=t_i v_i$. Its group node is the reference. For exceptions use a singleton node with $t_i=1$. The node set is exactly $D$, of size at most $1440d$, stopping the attempt on overflow. Each position $i$ in side $a=1,2$ has a group $g(i)$ and local data $(u_i,\tilde v_i)$. Let $k_{ga}$ be group counts. Under the null the true bit of any member is $s_{g(i)}t_i$, where $s_g$ is its node's bit. The same identity holds on alternative rows surviving the population deletion in the preceding proof.

For each pair of groups $g,h$ on opposite sides and proposed node parity $s=\pm1$, consider the unobserved matrix and its energy
\[
 L_{ij}=u_i^\top u_j-s\tilde v_i^\top\tilde v_j,\quad
 E_{ghs}=\sum_{i\in(g,1),j\in(h,2)}L_{ij}^2 .
\]
Compute estimates satisfying $E/2\le\widehat E\le 3E/2$ simultaneously, except with a fixed small probability $\beta$ independent of the visible data. For any parity declare it impossible if
\[
 \widehat E_{ghs}> 8\eta^2 k_{g1}k_{h2}.
\]
Reject if neither parity is possible. A single surviving parity is an edge constraint between nodes. Enforce all such constraints, including the positive self-parity and repeated constraints between two nodes. Reject contradictions. Choose roots of this graph and run exactly the node checks on $D$ and the reference and root checks on the fresh block. All these decisions precede any responses.

Under the null the actual node parity has $E\le4\eta^2 k_{g1}k_{h2}$. Thus no error occurs on a successful sketch. This statement uses pairwise gap bounds for the \emph{true} parity and does not assume any other candidate parity behaves well.

\smallhead{Implementing the estimates.}

Rank-one random tests for norms have a substantial literature~\cite{buj}. Draw independent fair signs per position and repetition. For each group and side retain only the two vectors $\sum_i r_i u_i$, $\sum_i r_i\tilde v_i$ and the count. Their cross-side inner products yield the scalar $Z=r^\top L r'$ for either parity. The two sides use independent signs even for equal node names. Direct expansion gives
\[
 \mathbb E Z^2=E,\qquad \mathbb E Z^4\le9 E^2.
\]
Indeed conditional on $r'$, the fourth moment is bounded by $3\|Lr'\|^4$. Expanding that norm squared twice and using Cauchy on pairs of rows and the one-dimensional fourth moment bound gives $\mathbb E\|Lr'\|^4\le3 E^2$. Averaging $256$ values of $Z^2$ has relative-error failure at most $1/8$ at tolerance $1/2$ by Chebyshev. Zero energies give zero exactly. A median of $O(\log(2d/\beta))$ independent averages gives the simultaneous bound by the binomial tail and a union bound over at most $2(1440d)^2$ entries. The same signs can be reused across group pairs. This proof needs no independence between those estimates.

Updating costs $O(md^2+md\log(2d/\beta))$. All group-pair evaluations cost $O(d^3\log(2d/\beta))$ by direct multiplication. Space is $O(d^2\log(2d/\beta))$. Since $n>d$ and $\beta$ is absolute, time is $O(md^2\log(2d))$. Each repetition uses only a constant number of $O(d)$-by-$O(d)$ products. Any exact arithmetic matrix multiplication with exponent strictly smaller than three, for example Strassen's recursion, makes their total $O(d^3)$ including the logarithm, leaving time $O(md^2)$ on this branch. The space bound remains unchanged.

\subsection{Power of the sketch}

Use the power argument in Section~\ref{sec:upper} with the following adjustments. Write $\Delta(z,z')=x^\top x'-y^\top y'$ for the actual signed gap. Replace the point-pair envelope $\mathbf 1_{\rm edge}$ for $w$ by
\[
 \mathbf 1_{\{\text{both endpoints survive the bad-regular deletion}\}}
 \,\Delta(z,z')^2/4.
\]
This is at most one. Even after all allowed deletions its integral is at least $\epsilon^2/(32d)$ by the squared-gap step of Lemma~\ref{lem:gram}. The same maximizer argument now fills the envelope at unsaturated pairs. Thus the same $\lambda=H/256$, all degree and group caps, and the same moment bounds for $I,W$ hold. In particular the event from Algorithm 1 with $I\ge\lambda/2$, $W\le648\lambda$ and the list within its cap has probability at least $1/72$ conditional on a good prefix and low bad-regular mass.

A retained position edge may fail to force a node discrepancy if its \emph{actual node parity} is allowed. Conditional on the signed core and a successful sketch without prior visible rejection, sum the inclusion probabilities $w$ of all such positions. These sum to at most
\[
 \frac14\sum_{g,h:\,s_g s_h\ {\rm allowed}} E_{gh,s_gs_h}
 \le4\eta^2 n^2 .
\]
The first inequality holds because each retained endpoint is either a singleton exception or a good regular row, on which the true bit equals its node bit times its assigned local sign. Extra terms from deleted rows in the group energy are nonnegative. The second uses the lower side of the sketch guarantee. This count bounds the conditional \emph{expectation} of invisible retained edges over the independent auxiliary thinning, even if some actual observed rows are bad.

Let $\mathcal E$ denote sketch success without prior rejection and at least $\lambda/8$ invisible retained edges. For $\eta\le 10^{-5}\epsilon/\sqrt d$,
\[
 \Pr(\mathcal E)
 \le 32\eta^2n^2/\lambda
 \le 32\cdot17\cdot256\cdot10^{-10}<1/288 .
\]
This is an unconditional subtraction on the good prefix. Choose $\beta\le1/288$. Except for an additional probability at most $1/288$, all estimated energies are accurate. Subtracting both failures from $1/72$ leaves probability at least $1/144$ where the attempt rejects visibly or at least $3\lambda/8$ isolated edges force a discrepancy. If fewer than $\lambda/8$ exceptions are discrepant, regular discrepant nodes carry at least $\lambda/4$ isolated edges. Apply exactly the weighted Cauchy inequality and independent validation from Algorithm 1. The event of overflow is independent of that validation and costs at most $1/144$ in the high bad-regular mass case.

The resulting single-attempt rejection probability on every alternative is bounded below by some absolute $\alpha>0$ uniformly for all $\beta\le1/288$. For clarity one can take
\[
 \alpha=\frac{1}{2\cdot144}\bigl(1-e^{-\rho/1440}\bigr),
 \qquad \rho=(256\cdot64\cdot648)^{-1}.
\]
Choose $R=\lceil\log(3)/\alpha\rceil$ independent attempts and then fix $\beta=\min(1/288,1/(3R))$. The null rejection probability by the union bound is at most $R\beta\le1/3$ and the alternative miss probability is at most $e^{-R\alpha}\le1/3$. All constants are absolute. The purpose of these deliberately weak constants is to remove any circularity between amplification and sketch precision.

These estimates allow occasional mistakes. The direct test always accepts the promised null. Neither arithmetic bound is a bit complexity or a numerical stability theorem.

\section{Quadratic working storage even at positive tolerance}\label{sec:schur}
\begin{theorem}[Eliminating unobserved signs]
For $\eta\le10^{-9}\epsilon/\sqrt d$, two-sided testing at the optimal pool and query scales uses $O(md^2)$ ordinary arithmetic operations and $O(d^2)$ working words, in one pass.
\end{theorem}
The preceding median method protects every pair of groups at once. Here we protect a single weighted witness in expectation. A Schur complement turns this aggregate test into a random choice of visible indices. Throughout we count exact real arithmetic, independent fair signs and uniform real draws. A comparison stream is output separately as in Section~\ref{sec:stream}.

Use 2048 independent attempts. Let $n$ be the available size of each of four equally sized blocks in an attempt, truncating it above at $\max(\lceil64\sqrt d/\epsilon\rceil,\lceil d/\epsilon\rceil)$. Assume $n\ge\lceil64\sqrt d/\epsilon\rceil$, which amounts to the original pool requirement up to an absolute factor. The upper truncation already lies beyond the $1/\epsilon$ budget floor. Write
\[
 H=\min(n\epsilon,n^2\epsilon^2/d),\quad
 t=H/(n\epsilon)\le1,\qquad
 \lambda=H/256\ge1 .
\]
In particular $n^2\epsilon^2/d\le17 H$.

\subsection{Visible groups}

For $n>d$ form greedy independent references $A$ from the first block as in Algorithm 1 with $\tau=\epsilon/(16\sqrt d)$. An input is added when every retained input has absolute inner product less than $\tau$ with it. Welch's bound gives $|A|\le2d$, and the conditional exceptional mass $e(A)$ of rows missing all references satisfies $\mathbb E e(A)\le2d/n$. Indeed the chance of each new birth exceeds or equals the final expected exceptional mass. Thus with probability at least $1/2$, $e(A)\le4d/n$.

Each fresh regular row is assigned to its first matching reference. Compare absolute Gram entries on that edge, rejecting differences above $2\eta$. Let $r_i$ be the sign of the product of its two canonical Gram entries. The input entry has absolute value at least $\tau>2\eta$, hence both are nonzero after the check. The row's true bit under the null must be $s_{g(i)}r_i$ where $g(i)$ denotes its reference and $s_g$ the true bit of that reference. Call a regular population row bad if the visible check fails or this identity fails. In the fourth block check the first $\lceil1/\epsilon\rceil$ fresh positions against their respective references whenever regular. If the conditional bad mass is at least $\epsilon/64$ this rejects with probability at least $1-e^{-1/64}$ independently of the middle blocks. Perform the fourth-block check even on a middle-block storage overflow.

For the two middle blocks $B_1,B_2$ of $n$ positions each use one node per reference, and one extra singleton node per exceptional position. On a singleton use $r_i=1$ and the row's own bit as $s_{g(i)}$. Stop the middle-block test if the node count exceeds $1440d$. With $e(A)\le4d/n$ this has probability at most $1/144$ by the conditional mean bound $10d$. Check regular-reference edges as above. For each reference group let $K_g$ count its assigned regular positions in both middle blocks and set the \emph{observable} weights
\[
 c_g=1+tK_g\quad\text{for references},\qquad c_g=1\quad\text{for exceptional positions}.
\]
No population frequencies are needed.

For $n\le d$, use the special case with no references. Every middle-block position is a separate singleton. Ignore the first and fourth blocks. There are then $2n$ nodes and no overflow.

\subsection{Streaming statistics}

For position $i$ take canonical representatives $u_i,v_i$ and $\tilde v_i=r_i v_i$. Independently per position draw one fair sign $\xi_i$. Keep the two vectors $\sum \xi_i u_i,\ \sum \xi_i\tilde v_i$ per group and side, as well as counts and node indices. For groups $g,h$ in the first and second middle blocks respectively and polarity $b=\pm1$ define
\[
 L_{ij}^{ghb}=u_i^\top u_j-b\tilde v_i^\top\tilde v_j,\qquad
 E_{ghb}=\sum_{i\in(g,1),\,j\in(h,2)}(L_{ij}^{ghb})^2,\qquad
 \widehat E_{ghb}=\left(\sum_{i,j}\xi_i\xi_j L_{ij}^{ghb}\right)^2 .
\]
Only the last quantity is computed, by two inner products of stored vectors. The two sides have independent signs even when $g=h$. Conditional on the full rows,
\[
 \mathbb E_\xi\widehat E_{ghb}=E_{ghb},\qquad
 \mathbb E_\xi\widehat E_{ghb}^2\le9E_{ghb}^2.
\]
Indeed, conditioning on the second side first gives a fourth moment bounded by $3\|L\xi'\|^4$. Expanding the expectation of that fourth power and using Cauchy on each pair of rows gives at most $3(\sum_{ij}L_{ij}^2)^2$ before the leading factor three. This is the familiar rank-one random-vector estimator.

No simultaneous relative-error guarantee is needed.

\subsection{Eliminating hidden interpolation variables}

For the unknown vector $s\in\{\pm1\}^{D}$ of true node labels define
\[
 F(s)=\min_{z\in\mathbb R^{D}}
 \left[\sum_g c_g(z_g-s_g)^2+
 \frac14\sum_{g,h,b}\widehat E_{ghb}(z_g+b z_h)^2\right].
\]
Here $D$ denotes the node set or its size as appropriate. An estimated penalty for proposed polarity $b$ is paid when the two signs have product $b$. In particular at $z=s$ the second sum including its factor equals $\sum_{g,h}\widehat E_{gh,s_gs_h}$.

Let $C=\operatorname{diag}(c_g)$ and let $L$ be the matrix of the second quadratic form. The matrix $L$ is symmetric diagonally dominant with nonnegative diagonal, since each summand is a positive multiple of $(z_g\pm z_h)^2$, allowing also a self-term. Thus
\[
 F(s)=s^\top Qs,\qquad Q=C-C(C+L)^{-1}C .
\]
This is related to Kron reduction of network Laplacians~\cite{kron}, here with both signs allowed and penalties attached to the observed nodes. The inverse always exists because $C\succeq I$. The matrix $Q$ is the Schur complement of the $z$ block in the displayed joint objective, so it is symmetric diagonally dominant with nonnegative diagonal and $0\le Q_{gg}\le c_g$. To see the dominance directly, eliminating a positive pivot $a_{kk}$ from a symmetric diagonally dominant matrix with nonnegative diagonal leaves row $i$ with dominance margin at least its old margin plus
\[
 |a_{ik}|\left(1-\sum_{j\ne k}|a_{kj}|/a_{kk}\right)\ge0 .
\]
All required pivots are positive by positive definiteness of $C+L$.

Write $\ell=\sum_i(Q_{ii}-\sum_{j\ne i}|Q_{ij}|)\ge0$. On sign vectors,
\[
 F(s)=\ell+4\sum_{i<j}|Q_{ij}|\mathbf1\{s_i s_j=\operatorname{sign}(Q_{ij})\}.
\]
The total weight $\ell+4\sum_{i<j}|Q_{ij}|$ is at most $2\sum_g c_g$. This permits a direct randomized test. Take the deterministic normalizer
\[
 M=4n\quad(n\le d),\qquad
 M=2(1440d+2H/\epsilon)\quad(n>d).
\]
Generate $\lceil 2^{30}M/H\rceil$ independent trials. A trial rejects without a request with probability $\ell/M$. With probability $4|Q_{ij}|/M$ it checks the indicated pair of labels and rejects exactly for the event in the indicator. The remaining probability is a no-op. All trials can be generated in advance. Conditional on the data and sketches, each has rejection probability $F(s)/M$. Zero off-diagonal entries get no mass. The index pairs alone are enough for the query schedule.

The label budget is $O(M/H+1/\epsilon)$, which gives the stated bound since
\[
 n/H=\max(1/\epsilon,d/(n\epsilon^2)),\qquad
 d/H=\max(d/(n\epsilon),d^2/(n^2\epsilon^2)).
\] On the larger branch the first term of $d/H$ is at most $1/\epsilon$. The truncation and fixed repetitions only change absolute constants. The per-trial probabilities can be sampled by a cumulative array and binary search in $O(\log(2d))$ time after $O(d^2)$ preparation. Computing all sketch products and the Schur complement takes $O(D^3+D^2 d)$ ordinary operations. As $D=O(\min(n,d))$, this is $O(nd^2)$ on either branch. Updating sketches and assigning references also fit in that time. The stored vectors and matrices take $O(d^2)$ words.

\subsection{Completeness}

Under the pointwise null the visible and fourth-block checks always pass. At $z=s$, the unsketched energies on actual polarities sum to at most $4\eta^2 n^2$, since every pair has gap at most $2\eta$. The conditional mean of $F(s)$ is bounded by the same number by sketch unbiasedness and the choice $z=s$. The union bound gives per-attempt false rejection probability at most
\[
 \left(2^{30}/H+1/M\right)4\eta^2 n^2
 \le 68(2^{30}+1)10^{-18},
\]
using $M\ge H$. Over 2048 attempts this is below $1/3$. When $\eta=0$ the result is one-sided.

\subsection{Soundness through a weighted population witness}

Fix a prefix including all its true bits with $e(A)\le4d/n$. On the small branch there is no prefix and no restriction. We may assume the regular bad mass is below $\epsilon/64$, by the fourth-block test. Remove the bad regular population rows in the analysis. Let $p_g$ be the original probability mass of good regular group $g$. For a population row pair $(z,z')$ write $\Delta(z,z')$ for its actual signed Gram gap. Define $w$ on the product of the original population law $\mu$ with itself satisfying
\[
 0\le w(z,z')\le\frac14\Delta(z,z')^2
       \mathbf1\{\text{both survive deletion}\},\qquad
 n^2\iint w\,d\mu\,d\mu=\lambda .
\]
Require the marginal on each side to be at most $1/(8n)$ pointwise almost everywhere, and the integral on each regular group on each side to be at most $(1+p_g H/\epsilon)/n^2$. These are population constraints used only for the analysis.

Use the allocation argument of Section~\ref{sec:upper} with this squared-gap envelope. On unsaturated points and groups the maximizer fills the envelope. After the same deletions Lemma~\ref{lem:gram} gives integrated squared gap at least $\epsilon^2/(8d)$, hence scaled maximum at least $H/32$ if it had been below $H/256$, a contradiction.

On the middle blocks put $w_{ij}=w(z_i,z_j)$ for cross pairs and $S=\sum_{ij}w_{ij}$. These are fractional weights, with no random edge sampling. Then
\[
 \mathbb E S=\lambda,\qquad \mathbb E S^2\le\lambda^2+5\lambda/4.
\]
Disjoint positions use independent rows. A given position pair has conditional expected weight at most $1/4$ among all \emph{other} pairs sharing one position, given its endpoints, by the marginal caps. Its own squared weight is at most its weight. For side $a=1,2$ let $Z_{ga}$ be total weight on that side in regular group $g$, and $Z_g$ the combined weight incident on node $g$. A self-pair counts twice for $Z_g$. For a singleton it is just the weight at that position. The same proof gives
\[
 \lambda_{ga}=\mathbb E Z_{ga}\le1+p_g H/\epsilon,\qquad
 \mathbb E Z_{ga}^2\le\lambda_{ga}^2+5\lambda_{ga}/4 .
\]

The denominator $c_g$ used by the algorithm depends on the same rows. To control it expand each $Z_{ga}^2$ into pair products and condition on the at most four positions occurring in a term. The other positions contain at least $n$ independent draws, each in that good group with probability $p_g$. Thus for $X\sim\operatorname{Bin}(n,p_g)$,
\[
 \mathbb E[1/c_g\mid\text{term positions}]
 \le\mathbb E\frac1{1+tX}
 \le\min\left(1,\frac1{t(n+1)p_g}\right)
 \le\frac2{1+p_g H/\epsilon}.
\]
Here $1/(1+tX)\le 1/(t(1+X))$, and the binomial expectation follows by integration of its generating function. Use the first bound when $p_g=0$. Consequently
\[
 \mathbb E\sum_{\rm regular\ g}\frac{Z_g^2}{c_g}
 \le 4\sum_{g,a}
 \frac{\lambda_{ga}^2+5\lambda_{ga}/4}{1+p_g H/\epsilon}
 \le 18\lambda .
\]
For singletons on either side the sum of squared incident weights has expectation at most $2(1+1/8)\lambda$, since only pairs sharing that same position enter the product. Therefore
\[
 \mathbb E\sum_g Z_g^2/c_g\le21\lambda .
\]
These statements can be evaluated on a hypothetical unlimited memory run, without conditioning on absence of overflow. If any regular edge fails its visible check, use an arbitrary relative sign there for all hypothetical calculations. Such positions have zero allocated weight.

\smallhead{Charging the random sketch to the witness.}

For the actual parity $b=s_gs_h$ of each group pair, put $R_{gh}=\widehat E_{ghb}/E_{ghb}$ when the denominator is nonzero, and one otherwise. Define $\bar w_{ij}=w_{ij} R_{g(i)g(j)}$. Let $\bar S,\bar Z_g$ be the corresponding totals. Every pair with positive weight has its endpoints correctly oriented relative to their nodes, by the deletion of bad regular rows. Consequently
\[
 \sum_{i\in(g,1),j\in(h,2)}\bar w_{ij}
 \le\widehat E_{gh,s_gs_h}/4 .
\]
In particular a zero denominator has no positive allocated weight.

Conditional on the middle blocks, $\mathbb E_\xi R_{gh}=1$ and $\mathbb E_\xi R_{gh}^2\le9$. Cauchy bounds any product expectation by nine, without independence between pairs. Therefore
\[
 \mathbb E\bar S=\lambda,\qquad
 \mathbb E\bar S^2\le9(\lambda^2+5\lambda/4),\qquad
 \mathbb E\sum_g\bar Z_g^2/c_g\le189\lambda.
\]
Cauchy--Schwarz gives $\Pr(\bar S\ge\lambda/2)\ge1/81$. Markov and the list-size estimate imply that simultaneously
\[
 \bar S\ge\lambda/2,\qquad
 \bar W=\sum_g\bar Z_g^2/c_g\le2^{16}\lambda,\qquad
 |D|\le1440d
\]
with probability at least $1/81-189/2^{16}-1/144>1/420$. No conditioning on the sketch returning small errors for every edge is involved.

\smallhead{A lower bound on the eliminated objective.}

Assume this event and no prior visible rejection. If $F(s)<\lambda/2^{22}$, take its minimizer and let $J$ be the nodes with $|z_g-s_g|>1/2$. Their total $c_g$ is below $4F(s)$. The weight of all cross pairs touching $J$ is at most
\[
 \sum_{g\in J}\bar Z_g\le \sqrt{4 F(s)\bar W}<\lambda/4 .
\]
Thus weight at least $\lambda/4$ survives. For any surviving pair, $|z_g+s_gs_h z_h|\ge1$. Its group-pair energy contribution to the objective is at least $\widehat E_{gh,s_gs_h}/4$, which dominates the \emph{total} surviving weight of that pair of groups. Summing over the groups gives $F(s)\ge\lambda/4$, a contradiction. We conclude
\[
 F(s)\ge\lambda/2^{22}=H/2^{30}.
\]
The sampled label comparisons now reject with probability at least $1-e^{-1}$ conditional on this event. A single attempt rejects every alternative with probability at least
\[
 \frac12\min\left(1-e^{-1/64},\frac{1-e^{-1}}{420}\right) .
\]
The factor one half pays for a good prefix. The probability of missing in all 2048 independent attempts is below $1/3$.

\section{Allowing a small mean squared error on the null}
\begin{theorem}[Two-sided mean tolerance]
Let $a=10^{-7}$. Under the same model, the same minimax pool and label rates hold, up to absolute constants, for the two-sided test
\[
 L_{\rm vec}\le a^2\epsilon^2/d
 \qquad\text{versus}\qquad L_{\rm vec}\ge\epsilon .
\]
The requests can still be fixed in a single batch given the visible lines. \end{theorem}The lower bound follows by inclusion of the original null. Full-density directional lower bounds follow as in Corollary~\ref{cor:cap}. Neither a sharp transition in the null tolerance nor a constant-fraction tolerant test is asserted.

Take the same definitions of $n,H,t,\lambda$ and four blocks as in the preceding section, now with 256 independent attempts. On $n\le d$ use no references or fourth-block checks. On $n>d$ retain the same greedy procedure and first matching reference rule with \textbf{larger threshold} $\tau=1/(2\sqrt d)$. Welch still gives $|A|\le 2d$. On a match use relative sign $r_i=\operatorname{sign}((u_i^\top u_{g(i)})(v_i^\top v_{g(i)}))$, with ties positive. Never reject directly on visible Gram differences. A regular row is bad when its true bit differs from $r_i s_{g(i)}$, where $s_g$ is the actual reference bit. The fourth block compares those bits for the first $\lceil 1/\epsilon\rceil$ positions whenever regular, as before. Use the same cap and observable weights $c_g$ on the node set of references plus exceptional positions. On exceptional positions take $r_i=1$ and $s_{g(i)}$ to be that position's bit.

\subsection{Why random greedy references are stable in expectation}

Fix a minimizing orthogonal map $T$ under the null, set $f(x,y)=\|Tx-y\|^2$, and write $\sigma^2=\int f\,d\mu\le a^2\epsilon^2/d$. For any two positions $x,x'$ here including their paired outputs, a wrong relative sign on a match requires
\[
 \tau^2\le |x^\top x'-y^\top y'|^2\le2(f(x,y)+f(x',y')) .
\]
An ordinary deterministic list of reference rows could include unrepresentative outliers. For the prescribed greedy rule let $U$ be the population rows still unmatched before a particular prefix draw. Conditional on the earlier draws, a new reference $z$ is retained precisely on $z\in U$. It captures exactly the rows $w\in U$ satisfying the symmetric relation $w\sim z$ of input overlap at least $\tau$ in absolute value. The expected captured mass times the new reference loss is
\[
 \int_U\!\int_U \mathbf1\{w\sim z\} f(z)\,d\mu(w)d\mu(z)
 =
 \int_U\!\int_U \mathbf1\{w\sim z\} f(w)\,d\mu(w)d\mu(z).
\]
The right side is the expected loss removed from the still-unmatched population. Summing across steps telescopes, since the first matching reference never changes. Thus the expected integral of the assigned reference's loss over regular rows is at most $\sigma^2$. The rows' own loss integral is also at most $\sigma^2$. For the conditional mass $b(A)$ of bad regular assignments,
\[
 \mathbb E b(A)\le4\sigma^2/\tau^2\le16a^2\epsilon^2 .
\]
This calculation includes the latent signs of the prefix. A reference must itself be unmatched when it is inserted. Skipping that condition could invalidate the symmetry argument.

\subsection{A second layer of hidden variables}

Write $s=(s_g)$ for the actual node bits, and $s_i^{\rm row}$ for the actual bit of a middle-block row, which is never needed by the computation except at singleton nodes. Introduce a real variable $z_i$ per middle-block position and $v_g'$ per node. Use the unmodified canonical representatives, and for each cross pair and proposed row polarity $b$ set
\[
 E_{ijb}=(u_i^\top u_j-b v_i^\top v_j)^2 .
\]
Define
\[
 F(s)=\min_{v',z}\left\{
 \sum_g c_g(v_g'-s_g)^2+
 \sum_i(z_i-r_i v'_{g(i)})^2+
 \frac14\sum_{i\in B_1,j\in B_2,b=\pm1} E_{ijb}(z_i+b z_j)^2
 \right\}.
\]
This joint quadratic form is symmetric diagonally dominant with nonnegative diagonal. The eliminated block is positive definite since vanishing at $s=0$ first forces $v'=0$ and then $z=0$. Elimination gives $F(s)=s^\top Qs$, where $Q$ is symmetric diagonally dominant with $0\le Q_{gg}\le c_g$, by the same pivot argument as before. The resulting label trials are identical there, now with $\lceil2^{26} M/H\rceil$ trials and the same deterministic normalizer $M$. The query order is unchanged. Direct construction and elimination cost $O(m^2d+m^3)$ arithmetic and $O(m^2+md)$ memory, or less with the truncation. The fourth-block test still runs after any middle-block overflow.

\smallhead{Completeness.}

At $v'_g=s_g,\ z_i=s_i^{\rm row}$, the first term vanishes and the second costs four per bad regular assignment. The expectation of the third term is at most $4n^2\sigma^2$ by the signed Gram bound and independence of the blocks. Consequently for $n>d$,
\[
 \mathbb E F(s)\le 8n\,\mathbb E b(A)+4n^2\sigma^2
 \le (128+68)a^2 H,
\]
since $n\epsilon^2\le H$ in this branch and $n^2\epsilon^2/d\le17H$. Compute the bound without conditioning on the absence of overflow, using a hypothetical unlimited run. On $n\le d$ the second term is zero and the bound still holds. The union bound for one attempt including the fourth block is at most
\[
 196(2^{26}+1)a^2+32a^2\epsilon .
\]
Over all 256 attempts this is below $1/3$. No conditional control of the projected energy for every possible reference choice has been assumed.

\smallhead{Soundness.}

The Welch and prefix-size arguments still imply a good prefix of probability at least $1/2$. If $b(A)\ge\epsilon/64$ the fourth-block test rejects with probability at least $1-e^{-1/64}$. Otherwise drop bad regular rows from the population only in the analysis. Apply the same allocation $w\le\Delta^2/4$ from the preceding section with pointwise marginal caps $1/(8n)$, regular group caps $(1+p_g H/\epsilon)/n^2$ and scaled total $\lambda=H/256$. Use its deterministic fractional realization on all cross pairs of the middle blocks, without the random signs used in the streaming algorithm. Retain the names $S=\sum w_{ij}$ and $Z_g$ for the total and the node endpoint weights. Also let $Y_i$ be the total incident on a single middle-block position $i$. The earlier proof, including the empirical denominator bound, gives
\[
 \mathbb E S=\lambda,\quad
 \mathbb E S^2\le\lambda^2+5\lambda/4,\quad
 \mathbb E W\le24\lambda,\qquad
 W=\sum_g Z_g^2/c_g+\sum_iY_i^2.
\]
Indeed the additional sum of position squares has expectation at most $2(1+1/8)\lambda$, just as for the singleton positions. Thus with probability at least $1/9-24/1024-1/144>1/16$,
\[
 S\ge\lambda/2,\qquad W\le1024\lambda,\qquad |D|\le1440d .
\]

On this event suppose $F(s)<\lambda/2^{18}$. For the minimizing variables discard nodes with $|v'_g-s_g|>1/4$ and positions with $|z_i-r_i v'_{g(i)}|>1/4$. The total node cost $\sum c_g$ discarded plus the number of discarded positions is at most $16F(s)$. The weight of all cross pairs touching these objects is at most $\sqrt{16F(s)W}<\lambda/4$ by Cauchy. Every surviving positive-weight pair has $|z_i-s_i^{\rm row}|\le1/2$ at both ends. Thus the term with $b=s_i^{\rm row}s_j^{\rm row}$ contributes at least $E_{ijb}/4\ge w_{ij}$. Summing forces $F(s)\ge\lambda/4$, a contradiction. Therefore $F(s)\ge H/2^{26}$ and the label trials reject with probability at least $1-e^{-1}$. The per-attempt lower bound
\[
 \frac12\min(1-e^{-1/64},(1-e^{-1})/16)
\]
makes the miss probability after 256 attempts below $1/3$.

\subsection{Dependence on actual labels}

The use of $v',z$ and the actual signs inside the proof never requests the unobserved row labels. Elimination, the matrix of pair penalties and the output distribution over comparisons depend only on the observed representatives, reference indices and the counts. In particular noisy references can create assignment errors, but those errors cost only a constant each in the completeness proof. Forcing every assigned bit to equal a reference exactly could amplify one assignment error into a whole row of false Gram conflicts.

\section{Adaptive lower bound}\label{sec:lower}

We first prove the result on a dictionary of orthogonal axes. We then show how to require a deterministic orientation for each observed pair of lines.

\smallhead{The floor.}
On a single axis let the null sign always be positive and the alternative sign be negative with probability $\epsilon/4$ independently per row. The alternative has loss $\epsilon$, and the two transcripts can differ with probability at most $q\epsilon/4$. Thus $q\ge4/(3\epsilon)$ is necessary.

\smallhead{The independent pool requirement.}
Give mass $\epsilon/2$ to $d-1$ equally likely axes and use the last as a positive dummy. On the rare axes assign fair signs once per axis under the null and independently per occurrence under the alternative. The alternative loss is $\epsilon$. Even with all signs visible, the mixtures agree up to the first repeat of a rare axis. Its probability is at most $\binom m2(\epsilon/2)^2/(d-1)$. Thus $m\gtrsim\sqrt d/\epsilon$ is necessary. This constraint does not follow from $m\ge q\ge C B$ alone. For example, with $\epsilon=d^{-2}$ and $m=q=\lceil d^{9/4}\rceil$ the latter inequalities eventually hold for each fixed $C$, but the repeat probability vanishes.

\smallhead{Hiding repeated labels.}
Put $p=\epsilon/2$. It suffices to consider $mp\le d/65536$, since otherwise $d\min(m,d)/(m^2\epsilon^2)\le32768/\epsilon$. Reserve a dummy axis and randomly partition the remaining $d-1$ axes into $h=\min(m,\lfloor(d-1)/2\rfloor)$ decoys and $\ell=d-1-h$ rare axes. Use $x=e_i$ and $y=\pm e_i$. Draw uniformly in each group with total masses
\[
 b=h/(64m)\quad\text{on decoys},\qquad p\quad\text{on rare axes},
\]
and assign the rest to the positive dummy. Under the null draw independent fair signs once per axis. Under the alternative use the same rule on decoys and fresh independent fair signs on each rare occurrence. For each fixed choice of persistent signs the two laws meet their respective promises. The alternative rare contribution is $2p$ for every map.

Write $J$ for the number of nondummy observations. Since $h\ge\min(m,d)/3$ and $p\le1/512$, we have $mp\le h/512$ when $h=m$, and $mp\le 3h/65536$ otherwise. Hence $\Pp(J>h/2)<.04$. Condition on any ordered tuple of axes with $J\le h/2$. Consider an axis occurring $t\ge2$ times. Given also the memberships of the \emph{other observed} axes, say $r$ rare and $s$ decoy, its posterior odds of being rare are
\[
 \frac{\ell-r}{h-s}\left(\frac{p h}{b\ell}\right)^t
 \ \le\ \frac{2\ell}{h}\left(\frac{64mp}{\ell}\right)^2
 \ \le\ C_1\,\frac{m^2\epsilon^2}{d\min(m,d)}.
\]
Indeed the first factor counts remaining possible labels and the likelihood ratio is per occurrence. The base $64mp/\ell\le128d/(65536(d-1))$ is less than one, so replacing $t$ by two gives an upper bound. The bound survives averaging over the other memberships.

Under the null, conditional on the axes, the entire adaptive query list is independent of the partition. Couple with the alternative using the same sign on the first queried occurrence of each axis. Until a repeated rare axis is queried there is no possible disagreement. A union bound over the \emph{null} query list therefore bounds transcript total variation by
\[
 .04+C_1 q\,m^2\epsilon^2/(d\min(m,d)).
\]
It must be at least $1/3$ for success under both mixtures. This proves the other term and hence the lower bound in Theorem~\ref{th:active}.

\begin{corollary}[Fixed labels]\label{cor:fixed}
At zero tolerance the signed testing rates of Theorem~\ref{th:active} still hold if the bit has to be a deterministic function of the input line, even if the output line must be the input line.
\end{corollary}
\begin{proof}
In the hiding example replace each nondummy axis by $N$ distinct unit input representatives at Euclidean distance at most $\delta$ from that axis, chosen uniformly within the group of $N$. Choose the neighborhoods disjoint as lines and use the same sets in both experiments. Representatives can be made canonical. Set $y$ equal to the signed representative itself. Under the null all signs within each group are constant. To preserve exact feasibility for arbitrary such signs, give each group its own two-dimensional orthogonal plane and keep the dummy perpendicular. Run the construction with $1+\lfloor(d-1)/2\rfloor$ axes before this expansion. Replacing dimension by a constant fraction changes the rate by only an absolute factor. For bounded dimensions the floor suffices, since $m\ge q\gtrsim1/\epsilon$ implies $d/(m\epsilon^2)=O(1/\epsilon)$.

Use rare mass $p=\epsilon$ and independently choose a uniformly permuted balanced list of signs on each rare group under the alternative, with $N$ even. For every $Q$, replacing representatives by their axes changes any signed squared error by at most $4\delta$, by the inner product formula. Thus the alternative risk is at least $2\epsilon-4\delta\ge\epsilon$ for $\delta\le\epsilon/8$. The indistinguishability proof above applies with constants changed. More explicitly, take the small-$mp$ regime with this new $p$ and reduced dimension. The mean bound on $J/h$ for $h=m$ becomes $1/64+1/256$, still giving $\Pp(J>h/2)<.04$. Within-group indices are independent of membership. The first queried bit of each rare group is fair regardless of index. Coupling first replies again suffices. No limit in $N$ is required here, and $N=2$ works. The same construction without decoys gives the independent pool requirement, since the observation laws still coincide before a rare group repeats.

For the floor use a single group of $N\ge 2/\epsilon$ distinct nearby lines with a uniformly chosen fraction $f=\lceil N\epsilon/2\rceil/N\le\epsilon$ negative under the alternative. The identity is feasible for the positive null. The alternative risk is at least $4f-4\delta\ge\epsilon$. Any null query list hits a negative with probability at most $q f$, proving the floor.
\end{proof}

\subsection{No zero inner products are needed}
\begin{corollary}[Continuous hard instances]\label{cor:cap}
For every positive tolerance in Theorem~\ref{th:active}, its lower bounds persist for joint densities on pairs of spheres, including deterministic bits as functions of the input line. With probability one every pair of independent vectors on each side has a nonzero inner product.
\end{corollary}
\begin{proof}
For every positive tolerance $\eta$ arbitrarily small, perturb each dictionary axis into a tiny spherical cap of Euclidean radius $\delta\le\min(\eta/4,\epsilon/16)$ with a common absolutely continuous law in the cap across the two hypotheses. Use the signed target equal to the same perturbed direction times the hidden sign. A diagonal map for the axis null incurs norm error at most $2\delta$. In the decoy and rare-repeat arguments fresh independent alternative signs on rare axes still contribute exactly $2p$ for every map. Conditional on axis names, the additional observed directions are independent of all memberships. The posterior-odds and first-query coupling are unchanged. In the single-axis floor example, the sign independent of direction is negative with probability $\epsilon/4$, so the alternative risk is exactly $\epsilon$, attained by the identity. Both Gram matrices have no off-diagonal zeros almost surely, including between independent draws across distinct caps.

For deterministic labels, use a balanced two-subcap construction inside every nondummy cap with the two signs chosen by a uniform permutation, or its $N$-way split for the floor. The subcaps are disjoint in line space. Assign positive probability $1/N$ to each with an absolutely continuous law there. Every sign is then a fixed function of the input line after fixing the permutation. The perturbed signed risk differs pointwise from its axis ideal by at most $4\delta$. The mass choices $p=\epsilon$ and $f\in[\epsilon/2,\epsilon]$ suffice. Full dimension $d$ is available for groups because pointwise positive tolerance removes the need for exactly orthogonal planes. This proves a lower bound where both marginal directional laws are absolutely continuous. The paired law with identical lines is singular. If a joint density on the two spheres is desired, draw the unsigned target independently in the same cap and use the same perturbation estimates, canonicalizing whole caps measurably first. For the stochastic-label floor in that variant take negative probability $\epsilon/2$ to keep slack. Hidden axis and subcap information still screens off the added jitter from the membership prior, and relative signs are recovered from known cap conventions. Under this variant the output line need no longer equal the input line.

For the joint-density construction choose line representatives in each disjoint cap by taking a positive inner product with its center. The bit is deterministic in these conventions. All known representative changes can be undone at zero label cost. For the first-nonzero-coordinate convention, rotate the dictionary generically so all first coordinates are nonzero, and choose caps small enough that each stays in its sign chart. Use this convention in the deterministic assertion. All nondummy groups use identical subcap sampling laws under both hypotheses. Persistent labels remain constant within a decoy group.
\end{proof}
\smallhead{Latent directions.}
Given a latent pair and unit observations within norm $\delta$ of each true vector, assume the returned bit correctly synchronizes the *observed* representatives. A latent pointwise norm guarantee $\eta_0$ implies an observed pointwise norm guarantee $\eta_0+2\delta$. The square root of signed population loss changes by at most $2\delta$ by the reverse triangle inequality in $L^2$ and taking the infimum over maps. Thus an observed threshold $\epsilon'=\epsilon/4$ suffices if $2\delta\le\sqrt\epsilon/2$ and $\eta_0+2\delta\le\epsilon'/(100\sqrt d)$. Independent observations, including their perturbations, are part of this version. The result does not assert a threshold for label corruption, data-dependent pool-wide adversarial noise, or an average-error null.

\subsection{A discontinuity on distributions with no orthogonal pairs}

\begin{proposition}[Exact connectivity]\label{prop:generic}
Restrict both hypotheses to laws for which two independent inputs have nonzero inner product almost surely. At $\eta=0$ the sharp requirements are $m\gtrsim\sqrt d/\epsilon$ and $q\gtrsim1/\epsilon$, up to absolute constants. At every positive tolerance in Theorem~\ref{th:active} the full budget $B$ is necessary in this class.
\end{proposition}
\begin{proof}
In one attempt set aside one row as the root. Conditional on its signed value, every fresh row has a nonzero input comparison almost surely. Call a row defective if the magnitude identity with the root fails or the true relative sign violates the required parity. At defective mass at least $\epsilon/64$, querying the root and $O(1/\epsilon)$ fresh rows catches a defect with constant probability. Otherwise delete the defective population for analysis only. In two further lists of size $C\sqrt d/\epsilon$, Lemmas~\ref{lem:gram} and~\ref{lem:matching} find a conflicting pair of surviving positions with constant probability, since even a further deletion of mass $\epsilon/64$ leaves the required gap mass. Both signs are forced relative to the root by the visible edges. The pair therefore fails the unsigned feasibility test on the pool. This argument checks actual sampled triangles, including the root, and uses one batch.

The single-axis floor still applies. For the pool obstruction use $D=d-1$ rare names $u_i=a e_0+\sqrt{1-a^2}e_i$, $a=1/2$, with total mass $p=\epsilon$ split equally, and a dummy $(e_0,e_0)$ otherwise. Under a random null choose one uniform permutation $\pi$ and set $y=u_{\pi(i)}$ at $x=u_i$. Under the alternative draw both rare names independently and uniformly on every rare occurrence. The cross moment under the alternative is
\[
 (1-p)e_0e_0^\T+p\bar u\bar u^\T,\qquad
 \bar u=D^{-1}\sum_i u_i .
\]
It is positive semidefinite, so the optimal loss is $2p(1-a^2)(1-1/D)>\epsilon$. Sequentially couple rare names until a source or target repeats. The probability of a repeat under the independent law is at most $2\binom m2 p^2/D$. Even full orientations cannot distinguish the mixtures before that event. Every inner product on either side is positive. The last assertion follows from Corollary~\ref{cor:cap}.
\end{proof}

The jump is in a worst-case class. At each positive tolerance the hard laws may concentrate on smaller caps. For a fixed distribution with a uniform comparison margin above $\tau$, the same root analysis works with the guarded checks. Thus nonzero overlap alone behaves very differently from overlap bounded away from the noise scale.

\section{What changes if the task changes?}

\subsection{Line testing}

For the upper bound insert observations until they become infeasible. At any feasible prefix take an arbitrary map fitting its lines. Under the alternative the next line violates that map with conditional probability at least $\epsilon/2$, since pointwise line loss is at most two. Each such event either terminates the process or consumes a step from Lemma~\ref{lem:rank}. Summing the conditional probabilities up to any truncated stopping time gives expected time to infeasibility at most $2(2d+1)/\epsilon$. Markov's inequality gives the required upper bound.

For the lower bound use a dummy coordinate and $D=d-1$ other coordinates. With probability $p=2\epsilon$ choose a uniformly random unordered edge $i<j$ among these $D$ coordinates and set
\[
 x=(e_i+e_j)/\sqrt2,\qquad y=(\xi_i e_i+\xi_j e_j)/\sqrt2.
\]
Use the identical dummy pair otherwise. Under the null choose fair independent vertex signs once for the entire distribution. Under the alternative generate fresh independent signs at each occurrence. Under the null a diagonal orthogonal map suffices. Under the alternative the two possible output lines conditional on an edge are orthogonal and equally likely. The expected absolute inner product with any unit vector is at most $1/\sqrt2$, hence $\Lpr\ge p(2-\sqrt2)>\epsilon$.

The observed line for each edge reveals the product $\xi_i\xi_j$. On a forest of sampled edges, with repeated edges counted as cycles of length two, these products are independent fair signs under the null. They have exactly that law under the alternative. A union bound over simple cycles, ordering vertices and distinct occurrence slots, gives probability of any cycle at most
\[
 \sum_{r\ge2}\left(\frac{2mp}{D-1}\right)^r
\]
whenever the ratio is below one. This is less than $1/3$ for $m\le c d/\epsilon$ with a small enough constant. The two mixtures are consequently too close for the required test.

\subsection{Learning a map}

Under a realizable signed law, maintain any orthogonal fit to the past. A new pair with input inside the current span costs zero. The sum of online squared errors on $m+1$ draws is at most $4d$, because every other row increases rank. Output the fit after a uniformly random number of training rows between zero and $m$. Independence shows that expected population loss is at most $4d/(m+1)$.

Conversely choose a dummy pair of mass $1-2\epsilon$ and put the remaining mass uniformly on $d-1$ axes with independent fixed fair signs. On an unseen axis any orthogonal prediction has conditional mean loss two. Averaging over signs gives the lower bound
\[
 4\epsilon\left(1-\frac{2\epsilon}{d-1}\right)^m ,
\]
which exceeds $\epsilon$ for $m<c d/\epsilon$. Together with the full-sign upper bound and the pool obstruction this proves Theorem~\ref{th:compare}.

\section{Checks at finite sample sizes}

Let $D=d-1$ and set $\epsilon=1/256$. On the rare-axis alternative let $a_j(t)$ be the probability of seeing $j$ distinct rare names and no sign disagreement by time $t$. Starting at $a_0(0)=1$, transfer mass from state $j$ to itself with factor $1-p+pj/(2D)$ and to $j+1$ with factor $p(1-j/D)$, where $p=\epsilon/2$. Lost mass is the rejection probability with every orientation checked. Direct enumeration for $D=1,2,3$, $m=1,\ldots,5$ with equiprobable signed symbols and dummy agreed to $10^{-12}$.

On the line alternative with mass $2\epsilon$, simulate the parity constraints on vertices using a disjoint-set forest with parity offsets. A contradiction certifies a line violation. Indeed, on two distinct incident edges, agreement of the Gram entries after reorientation forces the signed coefficients to agree at their shared vertex. Parallel edges must report the same line. Conversely consistent vertex signs give a diagonal fit.

\begin{center}\small
\begin{tabular}{rrrcrr}
\toprule
&\multicolumn{2}{c}{Signed axes, exact}& &\multicolumn{2}{c}{Lines, simulation}\\
\cmidrule{2-3}\cmidrule{5-6}
$D$&$\sqrt D/\epsilon$&$4\sqrt D/\epsilon$&&$D/(2\epsilon)$&$D/\epsilon$\\
\midrule
16  & .0571 & .5519 && 3191/4096 & 4090/4096\\
64  & .0588 & .5893 && 4019/4096 & 4096/4096\\
256 & .0597 & .6100 && 4096/4096 & 4096/4096\\
\bottomrule
\end{tabular}
\end{center}
Entries give rejection probabilities or counts at the indicated pool sizes. The Monte Carlo standard error in each simulated cell is at most $.0079$. A cell with no observed miss does not prove probability one. The source archive includes intermediate pool sizes and a separate check of the posterior counting formula. These synthetic laws have different rare masses and mechanisms. They check the component calculations. They cannot estimate the minimax constant.

\section{The budget curve and the implemented tests}\label{sec:exp}

Figure~\ref{fig:law} separates the two resources. A claim about the slope on both sides of $d$ needs a pool floor well below $d$, hence $d\epsilon^2\gg1$. Even then, the minimax statement only controls multiplicative order. It cannot locate an empirical breakpoint.

\begin{figure}[!htb]
\centering\includegraphics[width=.96\linewidth]{law.pdf}
\caption{Budget formula at $d=2^{32}$ and $\epsilon=2^{-8}$, suppressing unknown constants. From left to right the vertical lines mark $\sqrt d/\epsilon$, $d$, $d/\sqrt\epsilon$ and $d/\epsilon$. The first is the fully oriented sample scale, the last is shared by line testing and learning. The shaded region at left is excluded up to constants.}
\label{fig:law}
\end{figure}

\smallhead{Protocol.}
Set $d=32{,}768$. Use one dummy block, $k=\lfloor(d/w-1)/2\rfloor$ rare blocks and $k$ decoys of width $w\in\{1,2\}$ in mutually orthogonal subspaces. The respective total masses on rare and decoy blocks are $p=.08$ and $.8\min(1,d/m)$, uniform within each type. The dummy receives the rest. Each row in a block is a basis atom for $w=1$ or a uniform direction on a circle for $w=2$. Target lines equal input lines. The signs are persistent on decoys and dummy, and independent fair on rare occurrences. Thus the alternative has loss $2p=.16$ and the corresponding persistent null is exact. These sizes probe finite behavior at a larger separation than the theorem's parameter interval. The design deliberately changes the decoy law with $m$.

Every within-block comparison is nonzero almost surely. The basis algorithm therefore reduces exactly to first occurrences and parity comparisons. Integrating out unused angles and persistent sign conventions gives the same schedule and paid signs. Use four equal blocks, interleaving a shuffled position of $D$ with a fresh row of $C$ until both lists run out. Truncate this label-blind schedule at each budget, skipping self-comparisons and reusing replies. The baseline compares a uniform permutation of \emph{all} positions with the first occurrence of their block, with the same cache. Its use of the whole pool can help at small $m$. Both procedures have zero false positives in exact arithmetic on the matched null.

\begin{figure}[!htb]
\centering\includegraphics[width=.96\linewidth]{empirical.pdf}
\caption{First distinct-sign budget reaching two-thirds rejection across 320 independent pools per cell. Bars are pointwise, distribution-free 95\% quantile intervals from binomial ranks. An unreachable sparse point at $m=d/8$ is omitted. At that size the continuous active upper endpoint is censored. The horizontal scales are logarithmic.}
\label{fig:emp}
\end{figure}

\smallhead{Results.}
Across 5,760 pools there was a large-pool advantage without a clean break exactly at $d$. At $m=d$ the sparse list procedure needed 348 signs (interval 309--409) and the baseline 374 (319--416). At $8d$ the counts were 31 (28--34) and 65 (54--74). On planes at $8d$ they were 22 (19--25) and 48 (41--55). At $d/8$ the sparse list procedure detected only 138 of 320 even at exhaustion, against 267 for the baseline. Over $d$ to $8d$ the endpoint log slopes of the two active curves were about $-1.16$ and $-1.17$. Neither establishes a quadratic empirical law. The curves in Figure~\ref{fig:emp} are for these alternatives and schedules.

\smallhead{Noisy rows.}
A separate implementation uses the general paired-basis data structure and the direct threshold graph. At $d=16,m=128$, draw each input uniformly on the unit sphere of a uniformly selected four-dimensional coordinate block. Use a shared random orthogonal map, random sign conventions and a paired alternative with independent sign flips of probability $.06$. Before testing, add independent Gaussian vectors of covariance $\sigma^2 I_d/d$ on both sides, normalize, then cap each chordal displacement at $2\sigma$. No draw required clipping in this run. Under the null $\eta=4\sigma$ suffices. Under the alternative the independent flips alone force expected squared loss at least $.24$ for every map. At zero noise use a numerical cutoff $10^{-9}$. At positive noise use $\tau=5\eta$. This tests edge reliability beyond the small-noise theorem. The proof also works with any $2\eta<\tau$ satisfying $2\tau+2\eta\le g$ and the same reference-count bound.

Use up to twelve list positions and twelve holdout rows per attempt, with at most sixty signs for each method. The general implementations use the same row pairs and permutations. With zero noise both rejected 167 of 256 alternatives and no nulls. At every positive scale tested the exact procedure rejected every null before buying any signs. The guarded procedure had zero observed false positives at each scale and detected 167 of 256 alternatives at $10^{-6}$, 208 at $.02$ and none at $.05$ or $.1$. At the last two scales $\tau\ge1$ precludes links almost surely. The observed power rise at moderate noise came with more paid signs, from 15.87 on average at $10^{-6}$ to 24.85 at $.02$ under a common cap. The collapse is a limitation of the chosen rule. It supplies no impossibility result for other tests.

\begin{figure}[!htb]
\centering\includegraphics[width=.96\linewidth]{noise.pdf}
\caption{Matched noise stress test with 256 seeds reused across scales. Shading shows pointwise Wilson 95\% intervals. Rejecting every alternative has no value when the same procedure rejects every null.}
\label{fig:noise}
\end{figure}

\section{Scope}
The positive-tolerance lower construction is allowed to vary with $\eta$. The model still requires correctly reported bits and independent samples. A small mean residual need not preserve individual links. The thresholds for larger mean or pointwise tolerances and floating-point stability under ill conditioning are open. No downstream performance claim or general bound on trained encoders follows from these synthetic experiments. The supplementary programs include a brute-force comparison on 4,096 three-row feasibility problems, a joint merge and rank update and 512 comparisons between dense and streaming schedules including infeasible inputs. All matched. The separate quadratic-form checks cover 3,556 two-level reductions, 500 signed moment matrices and 2,592 first-reference identities. These test the algebra. The power curves concern Algorithm 1, not the sketch variants.

\appendix
\section{An alternative exact-null proof}\label{sec:appendix}

This appendix gives the earlier span-based argument for finite support. Here regularity means exact membership in one prefix component span. This is stronger than the threshold assignment in Algorithm 1. The benefit is that a different representative can certify a missing witness.

We give a procedure with a fixed positive probability of rejection whenever the signed risk is at least $\epsilon$. Use a constant number of independent copies to reach $2/3$. Each copy has three blocks of $n$ rows with $n$ a constant fraction of $m$. The separate pool requirement $m\ge C\sqrt d/\epsilon$ ensures $n\epsilon$ and $n^2\epsilon^2/d$ exceed any needed absolute constants. Rescaling $m$ by a fixed constant changes $B$ by at most a constant factor.

\smallhead{Common step.}
Test feasibility of the observed lines, rejecting immediately if it fails. For $n\le d$ use just the last two blocks. With constant probability the implicit signed conflict graph has a matching of size
\[
 \Omega\big(\min(n\epsilon,n^2\epsilon^2/d)\big)
\]
by Lemmas~\ref{lem:gram} and \ref{lem:matching}. Check uniformly chosen vertices with their roots as in Section~3. Sampling $O(1/\epsilon+d/(n\epsilon^2))$ vertices suffices to hit a discrepancy with constant probability. In general on a list of size $D$ with $h$ discrepancies the miss probability in $t$ independent tests is at most $\exp(-th/D)$. Repeated requests can be cached.

\subsection{A reduced list for large pools}

Suppose $n>d$. Choose a prefix $A$ of the first block with length uniform on $\{0,\ldots,n-1\}$, independent of the data. Call the next two full blocks $B_1,B_2$. Use only $A,B_1,B_2$ in this copy. With respect to the feasible prefix $A$, classify a row as follows.
\begin{enumerate}
\item It is \emph{incompatible} if adjoining it destroys line feasibility.
\item It is \emph{regular} if compatible and its input lies in the span of a component of $A$. That component is its group. The output line is forced.
\item All other rows are \emph{exceptional}.
\end{enumerate}
Form a list $D$ from $B_1,B_2$ of all exceptional rows and all regular rows whose group appears at most $K$ times among the regular rows of these two blocks combined. Here $K$ is a large absolute constant. An empty prefix makes every row exceptional.

\smallhead{The requests.}
Make all the following choices using only line data and random coins.
\begin{enumerate}
\item Sample $O(1/\epsilon)$ positions uniformly in $B_1,B_2$. For regular positions, check the bit against the prediction from its root in $A$.
\item Check $O(1/\epsilon)$ uniformly chosen positions in $B_1,B_2$ against their roots in the graph of $A,B_1,B_2$.
\item In $D$, if nonempty, check $O(1/\epsilon+d^2/(n^2\epsilon^2))$ uniformly chosen positions against roots in that same full graph.
\end{enumerate}
Reject on a discrepancy. The roots for the two graphs can differ. In the first check the path from a root in $A$ extends to the regular vertex by at least one edge. No bit is needed to form $D$ or choose any path. All checks are sound under the signed null.

\subsection{Why the reduced list works}

For fixed feasible $A$ let $e(A)$ be the population mass of exceptional rows. By summing Lemma~\ref{lem:rank} over a random first block up to infeasibility,
\[
 \E[\ind_{\{A\text{ feasible}\}} e(A)]\le 2d/n .
\]
With probability at least $.98$, $A$ is infeasible or $e(A)\le100d/n$. Fix such a feasible prefix, including its latent bits. If incompatible mass is at least $\epsilon/64$, a fresh block detects it with constant probability. Now use the actual bits at the roots of $A$ to define a map on each component span. Every regular row is good if its signed pair agrees with this map and bad otherwise. If bad regular mass is at least $\epsilon/64$, the first check succeeds with constant probability. To see this, sample distinct positions up to the available count. Their new rows are independent. In these two cases a failure of full line feasibility only helps.

Otherwise discard both types in the analysis. Call a group heavy when its total regular probability before discarding was at least $2/n$. Drop also the good rows in heavy groups with good mass below $1/n$. This costs at most the mass of the bad regular rows. We are left with
\begin{itemize}
\item groups of good regular rows $H_j$ of masses $p_j\ge1/n$,
\item a set $U$ of exceptional rows and good regular rows in groups of total regular mass less than $2/n$.
\end{itemize}
The $H_j$ all agree with a common map. Join group $j$ to a point $u$ in $U$ when some signed pair in $H_j$ conflicts with $u$. This makes \emph{every} good representative of the group an effective witness against $u$, subject to the prefix lines. In fact, respecting the lines of $A$ and the signed match for any such representative fixes the map on that component span, hence fixes the match on all of $H_j$. This step uses the group geometry. Counting ordinary conflicting pairs alone could miss the gain from a large pool.

\smallhead{Case 1. No small cover.}
Give left vertices weights $p_j$ and right vertices their population masses. Suppose no vertex cover of the last bipartite relation costs at most $\epsilon/64$. Greedily send mass along edges subject to endpoint capacities equal to these weights, with no other cap. At termination saturated vertices cover all edges, so total mass $a$ sent exceeds $\epsilon/128$. Write $a_j\le p_j$ for mass sent from $j$.

For analysis mark each occurrence of $u\in U$ in $B_2$ with an incident group $j$ with probability equal to the flow from $j$ to $u$ divided by the mass of $u$. Use mutually exclusive marks and leave any remaining probability unmarked. Let $X_j$ count $H_j$ in $B_1$ and $Y_j$ count marks $j$ in $B_2$. For each $j$ these are independent binomials with means $np_j,na_j$. We claim
\[
 M=\sum_j\min(X_j,Y_j),\quad
 \E M\ge cna,\qquad \E M^2\le (na)^2+na .
\]
Indeed a binomial of mean $s\ge1$ exceeds or equals $s/2$ with probability at least $1/8$ by its second moment. When $na_j<1$, $Y_j$ is positive with probability at least $na_j/2$, while $X_j$ is positive with constant probability. For the upper bound, mutually exclusive marks make $\sum_jY_j$ binomial with parameters $n,a$. Its second moment is $n(n-1)a^2+na$ and $M\le\sum_j Y_j$. Thus with constant probability there are $\Omega(n\epsilon)$ disjoint effective witnesses, all with endpoints in the two fresh blocks. Either the lines already fail, or each pair forces at least one full-graph discrepancy there. The second check suffices.

\smallhead{Case 2. A small cover.}
Remove its groups and right vertices. Every remaining conflict is internal to the remaining part $U'$ of $U$. Including the earlier discards, total mass deleted is at most $4\epsilon/64$. Even after a further deletion of mass $\epsilon/64$, Lemma~\ref{lem:gram} forces conflict mass at least $\epsilon^2/(64d)$ in $U'$. Apply Lemma~\ref{lem:matching} to that relation, using the original sampling law and isolating all points outside $U'$.

We need both endpoints in $D$. Conditional on the two endpoint values and retention of a particular edge in the proof of Lemma~\ref{lem:matching}, an exceptional endpoint is included automatically. For a regular endpoint, the expected size of its observed group is at most $2+2n(2/n)=6$. The chance of losing either endpoint is at most $12/K$. This conditioning precedes the isolation check. Thus the expected number of isolated retained edges with both ends in $D$ is at least $(3/4-12/K)\lambda$, with the same second moment upper bound as before. Choose $K=96$. With constant probability $D$ contains a matching of order $\min(n\epsilon,n^2\epsilon^2/d)$.

At most $Kd$ positions come from regular groups in $D$. In expectation at most $200d$ come from exceptional rows. By Markov's inequality, for a large enough absolute $C_0$, imposing $|D|\le C_0 d$ loses at most half the last constant probability. Each matched pair forces a discrepancy within $D$ if the lines remain feasible. Checking
\[
 O\left(\frac{d}{n\epsilon}+\frac{d^2}{n^2\epsilon^2}\right)
\]
positions from $D$ therefore suffices. This fits the stated budget since $n>d$. The cover, flow, population classifications, hidden bits and matchings were used only to analyze the three fixed batches. This completes the upper bound of Theorem~\ref{th:active}.

\end{document}